\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hmargin=27mm,vmargin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,needspace}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\osc}{osc}
\newcommand{\bmDist}{d_{\mathrm{BM}}}
\newcommand{\R}{\mathbb R}
\newcommand{\papertitle}{Sharp shape stability for the symmetric decagon centering gap}
\hypersetup{pdftitle={\papertitle},pdfauthor={Robert Barritz}}
\PaperTitle{\papertitle}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{20 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Among origin-symmetric decagons at a prescribed small Banach--Mazur distance
from the affine-regular hexagon, how far can a decagon move from the maximizer
of the centering gap while losing at most \(e\) in that gap?
Under the stated vertex-index premises, the largest displacement is
\(L(h)\sqrt e+O_h(e)\), where \(h\) is the distance excess above one and
\(L(h)=(2^{1/4}+2^{-1/4})h+O(h^2)\). The limit is taken as \(e\downarrow0\) at fixed
\(h>0\). Varying the radius of the four-contact family realizes the coefficient
in either direction. We determine its first-order metric speed by optimizing
the linear alignment of the two decagons. A linear loss in the other local
coordinates gives the upper bound for every near-maximizer and characterizes
the sequences attaining it.
\end{abstract}
\PaperAssuranceStatus{This is a provisional analytic result. The alignment
calculation has a geometric proof. The stability theorem uses earlier
provisional results identifying the actual vertex-index minima and their
extremizers. Two AI reviews examined the preceding proof note and manuscript.
Exact calculations and numerical tests support specific steps. Qualified human
mathematical examination and formal verification are undocumented. The
predecessor chain and the global argument still require independent
verification before the stability theorem can be treated as established.}

\section{The stability question}\label{sec:intro}
For a centrally symmetric convex body \(K=-K\subset\R^2\) with interior,
write \(N_K(x)=\inf\{a>0:x\in aK\}\). An enclosing polygon costs the sum of
\(N_K\) over its extreme vertices. The vertex index \(V(K)\) is the infimum of
that cost over all enclosing polygons \cite{bl}. Write \(W(K)\) for the
infimum over origin-centered parallelograms. The difference
\(G(K)=W(K)-V(K)\) measures the advantage of allowing unrestricted enclosures.

Use the multiplicative, untranslated Banach--Mazur distance
\[
 \bmDist(K,L)=\inf\{\rho\ge1:L\subset AK\subset\rho L,\ A\in {\rm GL}(2,\R)\}.
\]
Put \(H=\{(x,y): |x|,|y|,|y-x|\le1\}\) and \(\delta(K)=\bmDist(K,H)-1\).
Let \(\mathcal D_h\) consist of the origin-symmetric decagons with ten distinct
extreme vertices and \(\delta(K)=h\). Write \(M_{10}(h)=\sup_{K\in\mathcal D_h}G(K)\).
Under the premises below, the finite-extremizer theorem \cite[Theorem~1.1]{finite}
gives, for every sufficiently small \(h>0\), a maximizing decagon \(K_h^*\),
unique up to an invertible linear map. Its existence makes the following
shape question meaningful. Define the deficit and the modulus by
\begin{equation}\label{eq:mod}
 D(K)=M_{10}(h)-G(K),\qquad
 \omega_h(e)=\sup_{\substack{K\in\mathcal D_h\\D(K)\le e}}
                 \bigl(\bmDist(K,K_h^*)-1\bigr).
\end{equation}

\Needspace{10\baselineskip}
\begin{theorem}[Fixed-distance stability]\label{thm:main}
Assume the predecessor results specified below. For every sufficiently small
fixed \(h>0\), as \(e\downarrow0\),
\begin{equation}\label{eq:law}
 \omega_h(e)=L(h)\sqrt e+O_h(e),\qquad
 L(h)=h\,v(h)\sqrt{2/\kappa(h)}.
\end{equation}
Here \(\kappa(h)>0\) is the curvature in \eqref{eq:curve}, and \(v(h)>0\) is
the value of the five linear equations \eqref{eq:five}. As \(h\downarrow0\),
\[
 L(h)=(2^{1/4}+2^{-1/4})h+O(h^2).
\]
Either direction of radius variation on the four-contact family realizes
the leading coefficient for every sufficiently small positive deficit.
\end{theorem}

There are two alignment problems. Mapping a contact decagon onto a hexagon
sandwich checks that it belongs to \(\mathcal D_h\). Measuring its
displacement from \(K_h^*\) allows a new linear map between the two
\emph{decagons}. The crux of the local calculation is to show that even
the best such map leaves a nonzero relative velocity at the ends of the
short edge. Shape displacement is then linear in the radius change, while
stationarity makes the loss quadratic. To pass from this curve to every
competitor we use the quartic classification to localize decagons whose
gaps approach the maximum from below. In those coordinates each transverse
slack costs a positive amount to first order.

\paragraph{Predecessor assumptions.}
We use the author's provisional preprints in the editions cited.
The labels below agree with \cite[\S2.1]{finite} and \cite[\S2]{quartic}.
\begin{itemize}
\item H1 and H2 give the hexagon minimum \(3+2\sqrt2\), the cardinality and
triangle bounds, and the complete equality classification for localizing
enclosures, including off-center minimizers and their symmetry images.
Bezdek and Litvak give \(6\) as the value for affine-regular hexagons
\cite[Remark~2 after Theorem~4.1]{bl}. For comparison, the parallelogram
with vertices \(\pm(12/7,6/7),\ \pm(0,6/5)\) contains \(H\): its gauge
is \(7|x|/12+5|y-x/2|/6\), at most one at the six vertices of \(H\).
Its vertex cost is \(2(12/7+6/5)=204/35<6\). This upper bound leaves
the lower bound and the equality classification in H1--H2 to the cited sources.
\item P1 and P2 provide quantitative shape extraction and the comparison
of all relevant actual enclosures on a common radial interval, including
the range \(g\ge1-Lh\) for each fixed finite \(L\). In particular P2
gives the two global minimum formulas in \eqref{eq:clip}.
\item We use the quartic envelope and full-tail classification
\cite[Lemma~3.1 and Theorems~1.1, 5.2]{quartic}, the map compactness
argument of \cite[\S6]{cubicext}, and the analytic chart, saturation and
exact extremizer of \cite[\S\S3--6]{finite}. Section~\ref{sec:all}
identifies the steps needed for a sequence with positive deficit.
\end{itemize}
Both sides of \eqref{eq:law} use predecessor results. Even on the
attaining curve, P2 identifies the actual indices, and
\cite[Theorem~1.1]{finite} identifies the maximum from which the deficit is measured.
The relative alignment proof in Sections~\ref{sec:variation}--\ref{sec:width}
concerns the explicit analytic polygon family. It uses its contact equations
but does not require the vertex-index premises to minimize over linear maps.

\section{A radius variation at the prescribed distance}\label{sec:curve}
Write \(r=\sqrt2,\ T=1+r,\ G_0=2+r,\ s=2-r,\ \tau=r-1,\ \beta_*=r/3\),
and \(z_1=13/12+5r/6\). The parameter \(t\) measures radius in units of
\(h^2\):
\[
 Z_0=T+z_1h+th^2.
\]
Here are the coordinates needed from \cite[\S\S2.2--2.4, 5.1]{finite}.
Put \(\Gamma=G_0-ah\), \(\sigma=s+(b+s-\tau\beta)h\) and
\[
 U_y=1+\beta h-\beta h^2/\sigma,\qquad
 d=\frac{\Gamma hU_y}{1+\Gamma\beta h},\qquad
 M=\begin{pmatrix}1+h&\beta h\\ d&U_y\end{pmatrix}.
\]
The short-side contact sets \(g=[1+(1+\Gamma\beta)h]^{-1}\).
With the other two chart displacements \(\eta=\zeta=0\), the image
\(P(h,t)=M K(h,t)\) has ordered half-cycle
\begin{equation}\label{eq:vertices}
\begin{aligned}
 P_0&=(1+h,d), &P_1&=(1-h^2/(1-d),\,1+h),\\
 P_2&=(\beta h,U_y),&P_3&=(-\sigma,\,1+h-\sigma),&
 P_4&=(-1,0).
\end{aligned}
\end{equation}
The other five vertices are their negatives in the same order. Independent
linear changes of frame on two bodies preserve their relative distance.

For clarity, write \((A,D_v)=M^{-1}P_1\), \((z_x,z_y)=M^{-1}P_3\),
\(\theta=(z_y-1)/z_x\), \(U=1-gh\), and \(J_w=\Gamma gh\). The cap is
\(C_h=\Gamma/(\Gamma A-D_v)\); the gauge root \(Q_g(Z)\) near one satisfies
\[
 (z_y A-z_x D_v)\,Q_g[1+(A-D_v)(Z-Q_g)]-z_y A Z=0.
\]
Use \(F(Z,Q)\) for the diagonal scalar cost and \(W_d,C\) for the optimized
centered costs in the diagonal and competing orientations, respectively;
their rational and radical formulas are in \cite[\S2.3]{finite}.
The three remaining contacts are
\[
 Z_0-1=C_h,\qquad Q_g(Z_0)=1,\qquad C=W_d.
\]
Before imposing stationarity, these equations determine \(a,b,\beta\)
analytically in the rescaled chart as functions of \(h,t\); the corresponding
limiting Jacobian for the three residuals has determinant \(-3/2\)
\cite[\S5.1]{finite}. On a closed interval about \(t_0=t_*(0)\), the raw
parameters at \(h=0\) are independent of \(t\).

\begin{lemma}[Free radius]\label{lem:free}
Choose a sufficiently small closed interval about \(t_0\) inside
\[
  -(T-\tfrac12)/r<t-t_0<1/(2r).
\]
On this interval, for all sufficiently small \(h>0\)
the polygons \eqref{eq:vertices} are genuine and \(\delta(K(h,t))=h\).
Assuming P2 and the radial localization above, \(V=F(Z_0,1)\) and
\(W=W_d=C\) throughout that interval.
\end{lemma}
\begin{proof}
In \cite[\S5.2]{finite}, the turn, radial-order and two containment tests
give 65 positive constant terms and 34 positive linear terms. Their
leading signs depend only on the limiting raw parameters and persist
uniformly on this compact interval. In the cyclic numbering of that source,
the exact outer contacts are positive \(x\) at vertex 0, \(y\) at 1, and
\(y-x\) at 3. The inner side/hexagon-vertex pairs are
\((0,1),(2,2),(3,3),(4,3),(5,4),(7,5),(8,0),(9,0)\).
Substitution of \eqref{eq:vertices} gives all eleven identities for free
\(t\). Thus \(H\subset P(h,t)\subset(1+h)H\). For optimality, apply
the proof of \cite[Theorem~5.1]{finite}: subtract its six exact finite
contacts and factor \(gh>0\) out of the short-side row. A contrary sequence
with \(h\to0\) has a subsequence with convergent \(t\), the same limiting
rows, and, after removing a hexagon symmetry, the same cone containing
only the zero displacement. A nonzero normalized map displacement is
therefore impossible. With the map unchanged an exact outer contact
precludes a smaller factor. This proves the metric assertion.

The enclosure comparison in P2 gives
\begin{equation}\label{eq:clip}
 \begin{gathered}
 Q^\sharp(Z)=\max\{1,Z-C_h,Q_g(Z)\},\qquad
 V_d=\min_Z F(Z,Q^\sharp(Z)),\\
 V=\min\{V_d,C\},\qquad W=\min\{W_d,C\}.
 \end{gathered}
\end{equation}
The amplitude hypothesis holds since \(g=1-(1+G_0\beta_*)h+O(h^2)\)
uniformly. At \(Z_0\) the three entries of the maximum equal one.
On the common radial interval \(0<Q'_g<1\), while the cap branch has
slope one. The clipped branches are \(F(Z,1)\) on the left and
\(F(Z,Z-C_h)\) on the right. In the variable \(x=(Z-Z_e)/h^2\),
where \(Z_e\) is the relaxed stationary radius,
the junction tends to \(x_*+(t-t_0)\), \(x_*=-1/(2r)\).
The jets of \cite[\S\S2.4, 6.1--6.2]{finite} hence give the limiting
one-sided derivatives, after division by \(h^2\),
\[
 -\tfrac12+r(t-t_0),\qquad T-\tfrac12+r(t-t_0).
\]
The displayed interval in the lemma is exactly where the first limiting
slope is negative and the second positive. A closed subinterval keeps
both signs strict for sufficiently small \(h\). At its two limiting
endpoints one slope vanishes; the sign test there would need another term.
Both radial branch curvatures converge there, in the radius variable, to
\(4/(Z-1)^3>0\). The junction minimizes on this shorter radial collar.
All localized minimizing radii satisfy \(Z-Z_e=O(h^2)\) by
\cite[Lemma~4.1]{quartic}, hence enter it. P2 compares the other
enclosures, including the nonradial ones. The exact centered tie and
the positive leading term \(h^2/4\) of \(W_d-V_d\) now give the result.
\end{proof}

Write \(\mathcal J(h,t)=(W_d-F(Z_0,1)-h^2/4-c_*h^3)/h^4\), where
\(c_*=(36+35r)/48\). It extends analytically through \(h=0\).
The optimizing parameter \(t_*(h)\) satisfies \(\mathcal J_t=0\);
at \(h=0\) the objective is a constant minus \(r(t-t_0)^2/2\)
\cite[\S\S4.2, 5.1]{finite}. Thus, for \(u=t-t_*(h)\),
\begin{equation}\label{eq:curve}
 D_{\rm curve}=h^4\{\kappa(h)u^2/2+O(|u|^3)\},\qquad
 \kappa(h)=-\mathcal J_{tt}(h,t_*(h)),\qquad\kappa(0)=r.
\end{equation}

\section{The best relative alignment}\label{sec:variation}
In this section \(h>0\) is fixed. Evaluate the vertices at \(t=t_*(h)\).
Let \(n_i\) be the covector of side \(P_iP_{i+1}\), normalized by
\(n_iP_i=n_iP_{i+1}=1\), with \(P_5=-P_0\). The incidences of the two ends
of side \(i\) have labels \(2i,2i+1\). Opposite incidences give the same
test. Write \(\dot P_k=\partial_tP_k\) at fixed \(h\), including the
antipodal sign at \(k=5\). For a real \(2\times2\) matrix \(B\) and incidence
\(j=(i,k)\), put
\begin{equation}\label{eq:width}
 y_j(B)=n_iBP_k+b_j,\quad b_j=h^{-3} n_i\dot P_k,\qquad
 v(h)=\min_B\osc_j y_j(B),\quad \osc y=\max_j y_j-\min_j y_j.
\end{equation}
Adding a scalar identity to \(B\) translates all ten values equally.

\begin{proposition}\label{prop:tangent}
At either sign of \(u\), the optimal relative distance satisfies
\[
 \bmDist(K(h,t_*+u),K_h^*)-1=h^3v(h)|u|+O_h(u^2).
\]
The geometric calculation also holds with the explicit body \(K(h,t_*)\)
as base independently of its identification as the maximizing class.
\end{proposition}
\begin{proof}
Write \(P=P(h,t_*)\), \(P(u)=P(h,t_*+u)\). For a fixed alignment \(A\),
the product of the least dilation factors in \(AP(u)\subset aP\) and
\(P\subset bAP(u)\) gives a sandwich factor \(ab\), independent of scalar
rescaling of \(A\). Take \(A=I+uh^3 B\). Since \(P\) is genuine, at fixed
\(h\) every nonincident vertex-side pair has a strictly positive margin.
Only incidences can give the maximum containment norms for small \(u\).
In the forward norm their linear terms are \(uh^3y_j(B)\). In the
reverse norm, differentiating the moving incidence
\(n_i(t)P_k(t)=1\) gives \(\dot n_iP_k=-n_i\dot P_k\).
Together with \(A^{-1}=I-uh^3B+O_h(u^2)\), this reverses the signs.
The product is \(1+|u|h^3\osc_j y_j(B)+O_h(u^2)\), uniformly over bounded
\(B\). The homogeneous oscillation is a norm modulo scalar matrices:
if \(n_iBP_k=c\) at every incidence then the two normals at each
vertex annihilate \((B-cI)P_k\). The vertices span \(\R^2\), hence \(B=cI\).
Coercivity on the quotient implies that the minimum in \eqref{eq:width}
is attained.

It remains to take the infimum over \emph{all} alignments while retaining
the quadratic error. Use the normalized optimal sandwich
\(P\subset A_uP(u)\subset(1+\varepsilon_u)P\).
The identity alignment followed by rescaling gives \(\varepsilon_u=O_h(|u|)\).
Common inner and outer balls bound the maps and inverses, so optimal
maps exist and each subsequential limit preserves \(P\). The linear
symmetry group of \(P\) is finite since it acts faithfully on its vertices.
On a converging subsequence compose on the left with the inverse limiting
symmetry. The inclusions still hold and the map is \(I+E_u\) with \(E_u\to0\).
At each base incidence the outer and inner inclusions respectively give
\[
\begin{aligned}
 n_iE_uP_k &\le O_h(|u|+|u|\|E_u\|+u^2),\\
 -n_iE_uP_k &\le O_h(|u|+\|E_u\|^2+|u|\|E_u\|+u^2).
\end{aligned}
\]
The second line uses the moving normal and the inverse map. If
\(\|E_u\|/|u|\) were unbounded, division by \(\|E_u\|\) would give a unit
limit annihilated by all incidence tests. The two normals at each vertex
again force this limit to vanish. This contradiction gives a common bound
on \(E_u/(uh^3)\) after symmetry reduction at fixed \(h\). The preceding
expansion therefore applies uniformly to optimizers. Its linear term is
at least the minimum in \eqref{eq:width}; taking a minimizing \(B\) as
a trial gives the reverse inequality.
\end{proof}

\section{Computing the infinitesimal displacement}\label{sec:width}
\subsection{Normal velocities and the short edge}
The derivative at \(h=0\) of the active line in the rescaled chart,
normalized to \(dt=1\), gives
\[
 a_t/h\longrightarrow T^2,\qquad b_t/h\longrightarrow c=\tau/T,\qquad
 \beta_t=O(h^2)
\]
by \cite[Proposition~4.1 and \S5.1]{finite}. Specifically the limiting
derivatives of \((a-a_*)/h,(b-b_*)/h,(\beta-\beta_*)/h\) are
\(T^2,c,0\); joint analyticity supplies the additional power of \(h\) in
the last relation. Put \(u_d=-T^2\) and \(k=\lim\beta_t/h^2\). From the
coordinate formulas,
\(\sigma_t/h^2\to c,\ d_t/h^3\to u_d,\ (U_y)_t/h^3\to k\).
We can determine \(k\) directly by differentiating the centered tie.

Indeed \(M(A,D_v)^{\mathsf T}=P_1\), where \(P_1\) has velocity \(O(h^5)\).
The relation \(\theta=(1-h/\sigma)(1+h)-d\) comes from the edge through
\(e_2\), and \(\partial_tg=O(h^3)\). The derivatives of
\((A,D_v,\theta,U,J_w)\), divided by \(h^3\), consequently tend to
\[
  (-k,-k-u_d,c/s^2-u_d,0,u_d).
\]
At the limiting point, the differentials of the radical costs in
\cite[\S2.3]{finite} are
\[
 \mathrm d C=T\,\mathrm d(A/U)-\tfrac T2\,\mathrm d(D_v+J_w A/U),
 \qquad
 \mathrm d W_d=-\tfrac T2\,(\mathrm d A+\mathrm d D_v)+(T/r)\,\mathrm d\theta .
\]
Since \(C=W_d\) throughout the contact family,
\(3k=(r-1)u_d-rc/s^2\), giving \(k=-(2+3r)/6\).

Table~\ref{tab:signals} gives all limiting signals. The limiting vertices
are \(e_1,(1,1),e_2,(-s,\tau),-e_1\). At \(P_3\) the raw velocity has order
\(h^2\), but its leading motion is along the limiting side. To compute
the order-\(h^3\) normal velocities one must use the \emph{finite} normals
\((-1+h/\sigma,1)\) and \((-1,(1-\sigma)/(1+h-\sigma))\).
On the short side \(P_4,-P_0\) the normal is \((-1,h/d)\).
\begin{table}[ht]
\centering
\caption{Limiting normal signals at the ordered ends of each side.
The two ends of side 4 have the same limiting position.}\label{tab:signals}
\begin{tabular}{cccc}
\toprule
Side \(i\)&Limiting \(n_i\)&\(b_{2i}\)&\(b_{2i+1}\)\\
\midrule
0 & \((1,0)\) & \(0\)&\(0\)\\
1 & \((0,1)\) & \(0\)&\(k\)\\
2 & \((-1,1)\) & \(0\)&\(-c/s\)\\
3 & \((-1,1)\) & \(c/\tau\)&\(0\)\\
4 & \((-1,1/G_0)\) & \(0\)&\(V_0=T^2/G_0=1+1/r\)\\
\bottomrule
\end{tabular}
\end{table}

At the two ends of the short side the limiting linear-map contribution
is the same. No alignment can remove their signal difference \(V_0\).
Conversely \(B=\operatorname{diag}(0,V_0)\) puts all limiting values in
\([0,V_0]\). The limiting width is thus exactly \(V_0\). The short side
separates at positive \(h\), so a finite-\(h\) certificate is still needed.

\subsection{The five active equations}
\begin{proposition}\label{prop:basis}
For sufficiently small positive \(h\), normalize by \(\min_j y_j=0\).
The unique optimal tangent matrix and its width \(v(h)\) solve
\begin{equation}\label{eq:five}
 y_0=y_1=y_7=0,\qquad y_4=y_9=v.
\end{equation}
In particular \(v(h)=V_0+O(h)\).
\end{proposition}
\begin{proof}
At zero the three lower rows determine the entries \(B_{11},B_{12},B_{21}\),
row 9 determines \(v=V_0\), and row 4 determines \(B_{22}=V_0\).
The coefficient matrix is nonsingular. Factoring the short-side length
and using the finite normals above removes the singularities of the row
formulas. The five equations therefore have an analytic solution near zero.

\emph{Primal bounds.} At zero two additional inequalities are equalities:
\(y_8=0\) and \(y_2=v\). Write \(B=(B_{ij})\),
\(\lambda=h/(1-d)\) and \(\rho=(1-\sigma)/(1+h-\sigma)\).
The first side has normal \(n_0=(1,\lambda)/(1+\lambda)\).
Row 7 gives \(B_{11}=\rho B_{21}\). Since \(B(0)=\operatorname{diag}(0,V_0)\),
row 0 to first order gives \(B_{11}=-u_d h+O(h^2)\), using
\(\dot d/h^3\to u_d\). Row 1 gives \(B_{11}+B_{12}=-h V_0+O(h^2)\).
Consequently
\[
 B_{11}/h\to-u_d,\quad B_{12}/h\to u_d-V_0,\quad
 B_{21}/h\to-u_d,\quad B_{22}=V_0+O(h).
\]
Now \(y_8=B_{11}-(h/d)B_{21}\). To check row 2, subtract \(y_2\) from
\(y_4=v\). At \(P_2\) the signal in row 4 is
\(\beta(c/s^2)h+O(h^2)\), from \(n_2P_2=1\); at \(P_1\) the row 2
signal is \(O(h^2)\). Solving \(n_1P_1=n_1P_2=1\) for its side normal gives
\((-(1-\beta_*)h,1-\beta_*h)+O(h^2)\). Substitution yields
\[
 y_8/h\to T^2(1-1/G_0)>0,\qquad
 (v-y_2)/h\to\beta_*(2V_0+\tfrac12)>0 .
\]
The other unused margins are strictly positive at zero by
Table~\ref{tab:signals}. The selected solution is feasible.

\emph{Dual bound.} Represent the functional \(B\mapsto n_iBP_k\)
by \(A_j=n_i^{\mathsf T}P_k^{\mathsf T}\) in the Frobenius pairing
(with \(n_i\) a row and \(P_k\) a column). Each \(A_j\) has trace one.
Nonsingularity of \eqref{eq:five} gives the unique dependence
\begin{equation}\label{eq:dual}
 X A_0+Y A_1+Z' A_7=p A_4+(1-p)A_9,\qquad X+Y+Z'=1 .
\end{equation}
At zero \(X=1-1/G_0,\ Z'=1/G_0,\ Y=p=0\). For the two vanishing
weights use the antipodal representatives at \(P_0\) and \(e_1\) for rows
9 and 7, with covectors \(m_s=(1,-h/d)\) and \(m_7=(1,-\rho)\).
Write \([a,b]\) for the planar determinant. Take the determinant with
\(n_0\) of the second-column identity in \eqref{eq:dual}. Next multiply
\eqref{eq:dual} on the right by a vector orthogonal to \(P_0\) and take the
determinant with \(m_7\). The resulting expressions are
\[
 p=\frac{-d[n_0,m_s]}{U_y[n_0,n_2]-d[n_0,m_s]},\qquad
 Y=p\frac{[P_0,P_2][m_7,n_2]}{[P_0,P_1][m_7,n_0]} .
\]
In the first quotient, \(d/h\to G_0,\ [n_0,m_s]\to-1/G_0\)
and the denominator tends to one. In the second,
\([m_7,n_2]=1-\rho(1-h/\sigma)=h(1/s+1/(1-s))+O(h^2)\);
the remaining determinant ratio tends to one. Thus \(p/h\to1\) and
\(Y/h^2\to1/(s(1-s))\). All five weights are strictly positive for
small positive \(h\). Subtract the weighted lower values of \(y\) from the
weighted upper values. Equation~\eqref{eq:dual} cancels every term
depending on \(B\). The difference is bounded by the width for any
alignment and equals \(v\) for the selected one. Equality forces all
five weighted values onto their respective endpoints. After normalization
there is only one solution of \eqref{eq:five}.
\end{proof}

\paragraph{The optimal alignments at zero.}
With \(\min y_j=0\), the limiting optimal matrices are exactly
\[
 B=\begin{pmatrix}0&z\\0&x\end{pmatrix},\qquad
 -k\le x\le V_0,\qquad 0\le z\le x-1/r .
\]
Indeed \(y_9-y_8=V_0\) forces \(y_8=0\), and
\(y_8=(1-1/G_0)y_0+y_7/G_0\) forces \(y_0=y_7=0\).
These two equations set the first column to zero. Table~\ref{tab:signals}
then gives the ten values in order:
\[
 0,\ z,\ x,\ x+k,\ x-z,\ \tau(x-z)-c/s,\ \tau(x-z)+c/\tau,\ 0,\ 0,\ V_0 .
\]
Rows 1, 2, 3 and 5 give the stated bounds, using \(c/(s\tau)=1/r\).
Conversely \(1/r\le x-z\le V_0\) and \(\tau V_0+c/\tau<V_0\)
put all ten entries in \([0,V_0]\). Thus the normalized limiting set
also contains shears, for instance \(z=1/8,\ x=3/2\). At positive
\(h\) the weight \(Y\) is strictly positive even though it is of order
\(h^2\). This retains the equality condition lost in the limit.
Uniqueness of an optimal map at finite radius separation remains a separate question.

\section{From the contact family to every near-maximizer}\label{sec:all}
For the curve, \(\Delta Z=h^2u\). Proposition~\ref{prop:tangent} and
\eqref{eq:curve} therefore give, at fixed \(h\),
\[
 \bmDist(K(h,t_*+u),K_h^*)-1=h\,v(h)|\Delta Z|+O_h(|\Delta Z|^2),
 \qquad
 D_{\rm curve}=\tfrac12\kappa(h)(\Delta Z)^2+O_h(|\Delta Z|^3).
\]
This gives the coefficient in Theorem~\ref{thm:main} on one curve. To
obtain the upper bound we must control all shapes having small deficit.

\begin{lemma}[Entry into the local coordinates]\label{lem:entry}
Fix the neighborhood of the maximizing profile in the saturation
lemma \cite[Lemma~4.2]{finite}, shrinking it if necessary. There are
\(h_0,\varepsilon_0>0\) such that every \(K\in\mathcal D_h\) with
\(0<h<h_0\) and \(D(K)\le\varepsilon_0h^4\) has an actual lift in this
neighborhood. An actual lift uses an optimal hexagon sandwich map, a
minimizing localized diagonal radius, and the actual orientation loss.
\end{lemma}
\begin{proof}
If the statement fails, choose \(h_j<1/j\) decreasing to zero and
\(D_j/h_j^4\le 1/j\) with no such lift. The envelope has the expansion
\(M_{10}(h)=h^2/4+c_*h^3+d_*h^4+o(h^4)\) by
\cite[Theorem~1.1]{quartic} and \cite[Theorem~1.1]{finite}. Consequently
\[
 \frac{G(K_j)-h_j^2/4-c_*h_j^3}{h_j^4}\longrightarrow d_* .
\]
This is the hypothesis of the quartic equality classification. It still
holds when the gaps approach the maximum from below.

Here are the steps of the extraction in \cite[\S6.2]{finite} after this
limit is obtained. Lemma~3.1 and Theorem~5.2 of \cite{quartic} supply a
choice of admissible charts on a full tail and convergence of their six
shape controls to the maximizing profile. The one-sided switch condition
and equation~(23) there give \(\ell_j=(W_d-W)/h_j^4\to0\).
After removal of one hexagon symmetry on a subsequence, optimal map
displacements are \(o(1)\) by the compactness argument of
\cite[\S6]{cubicext}, then \(O(h_j^3)\) by the proof of
\cite[Lemma~3.2]{quartic}. Every limit after division by \(h_j^3\)
satisfies the homogeneous six contact inequalities with zero correction,
since the charts are at the actual distance. Their cone contains only
zero, so the scaled map displacements tend to zero.

For the radius, the proof of \cite[Lemma~4.1]{quartic} gives bounded
\(x_j=(Z_j-Z_{e,j})/h_j^2\) and uniform convergence of the normalized
clipped objectives on the localized interval. Their limiting objective,
up to an additive constant, is
\[
 \frac r2 x^2+T\max\{0,x-x_*,\tau(x-x_*)\},\qquad x_*=-1/(2r).
\]
Since \(0<\tau<1\), the maximum equals \((x-x_*)_+\). The left
and right slopes at \(x_*\) are \(-1/2\) and \(T-1/2\), and strict
convexity gives the unique minimizer \(x_*\). Any subsequence of minimizing
radii bounded away from \(x_*\) would have a further limit minimizing
that same function. Thus \(x_j\to x_*\); the rescaled threshold and
radius formulas in \cite[\S6.2]{finite} give \(q_j=(Q^\sharp(Z_j)-1)/h_j^2
\to0\) and \(t_j\to t_0\). The thirteen coordinates of this actual lift
now converge to the limiting profile on the retained subsequence,
contradicting the choice of \(K_j\). At any fixed \(h<h_0\) all sufficiently
small deficits eventually meet the lemma's hypothesis.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use Lemma~\ref{lem:entry} and let \(\mathbf s=(s_1,\dots,s_{12})\ge0\)
denote the twelve constraint slacks of an actual lift. In the notation
of \cite[\S\S3--4]{finite}, \(f(h,\mathbf s,t)\) is the normalized
objective in the analytic coordinates \((\mathbf s,t)\). The gap is
positive here, so \(V=V_d\). The actual choices of map, radius and
orientation loss give exactly
\(f=(G(K)-h^2/4-c_*h^3)/h^4\). With \(E=D(K)/h^4\), decompose
\begin{equation}\label{eq:split}
 E=A+R,\qquad A=\mathcal J(h,t_*)-\mathcal J(h,t),\qquad
 R=\mathcal J(h,t)-f(h,\mathbf s,t).
\end{equation}
There are positive constants \(k_s,K_s,k_t\) in the chosen box such that
\begin{equation}\label{eq:slack}
 k_s\sum_i s_i\le R\le K_s\sum_i s_i,\qquad
 A\ge k_t|t-t_*|^2/2 .
\end{equation}
Indeed, the slack derivatives of \(f\) are strictly negative and bounded
on the smaller product box by the proof of \cite[Lemma~4.2]{finite}.
Integrate on \((\theta\mathbf s,t)\), \(0\le\theta\le1\), and use strict
curvature on the zero-slack line. The intermediate points belong to
the domain of the analytic extension. Only the two endpoints need a
geometric interpretation.

At \((0,t)\) the actual polygon is the four-contact decagon of
Lemma~\ref{lem:free}. The inverse chart and vertex formulas are Lipschitz
on the smaller box at fixed \(h\). Thus in the same frames the paired
vertices at \((\mathbf s,t)\) and \((0,t)\) differ by at most
\(C(h)\sum_i s_i\). Their convex hulls have at most this Hausdorff
distance. If both contain a Euclidean ball of radius \(a>0\), Hausdorff
distance \(\eta\) gives each body inside \(1+\eta/a\) times the other.
The relative metric excess is therefore \(O_h(\sum_i s_i)=O_h(D(K))\).
The multiplicative triangle inequality in both directions gives
\[
 \bmDist(K,K_h^*)-1=h^3v(h)|t-t_*|+O_h(D(K)).
\]
Here the \(O_h((t-t_*)^2)\) in Proposition~\ref{prop:tangent} is absorbed
using \eqref{eq:slack}. Taylor expansion on the curve gives
\(|t-t_*|\le h^{-2}\sqrt{2D(K)/\kappa(h)}+O_h(D(K))\).
Taking the supremum over \(D(K)\le e\) gives the upper bound.

On the zero-slack family the deficit has a nondegenerate minimum at
\(t_*\). It is strictly monotone on each side on a sufficiently small
interval and takes every sufficiently small value \(e>0\) there.
Its two inverse branches satisfy
\(\Delta Z=\pm\sqrt{2e/\kappa(h)}+O_h(e)\). Substitution in the best
relative distance proves the matching lower bound on both sides.
Finally \(\kappa(h)=r+O(h)\) and \(v(h)=1+1/r+O(h)\). Since
\((1+1/r)\sqrt{2/r}=2^{1/4}+2^{-1/4}\), this proves \eqref{eq:law}.
\end{proof}

\begin{corollary}[Sequences attaining the coefficient]\label{cor:sharp}
Fix sufficiently small \(h>0\). For \(K_j\in\mathcal D_h\) with
\(D_j=D(K_j)>0\) tending to zero, the ratio
\((\bmDist(K_j,K_h^*)-1)/\sqrt{D_j}\) tends to \(L(h)\) exactly when,
in an admissible actual local lift, \(\sum_i s_{i,j}=o(D_j/h^4)\).
It suffices to have this condition for one selection of such lifts,
and it then holds for every selection in the fixed neighborhood.
\end{corollary}
\begin{proof}
Use \(E_j,A_j,R_j\) from \eqref{eq:split}. The reverse triangle estimate
above and the curve expansion give
\[
 \frac{\bmDist(K_j,K_h^*)-1}{\sqrt{D_j}}
  =L(h)\sqrt{1-R_j/E_j}+o(1).
\]
This includes \(A_j=0\), when the transverse distance is \(O_h(D_j)\).
Use \eqref{eq:slack} and \(L(h)>0\). The ratio on the left is intrinsic
to the bodies, which proves the assertion about selections.
\end{proof}

\section{Scope, further extensions, and assurance}
\paragraph{Scope and further directions.}
The limit in the deficit is taken at each fixed positive \(h\).
The factor \(h\) in \(L(h)\) describes the subsequent limit as \(h\) tends
to zero. A bound on the remainder uniform in a joint range of \(e,h\),
or an effective cutoff for \(h\), would require additional estimates.

\paragraph{Research standard, status and verification.}
The author's own \emph{AI Assisted Mathematical Research Public Release
Standard} (AIM-R), version 2.6, editorial edition 2 \cite{aimr}, and its
organization and readability companion \cite{guide} govern this work.
The results are provisional analytic candidates. Finite algebra, polygon
and optimization checks support the indicated steps. The assumptions in
Section~\ref{sec:intro} remain essential to the global theorem.

\paragraph{AI assistance and actual human assessment.}
Robert Barritz directed the investigation and retains responsibility.
Codex developed the proof and checks and prepared the manuscript. ChatGPT
(OpenAI) reviewed the preceding proof note and supplied the second optimal
alignment of the limiting problem. Claude (Anthropic) reviewed Revision~1
and checked the free-radius interval and finite alignments. The extent of the author's technical
examination is unrecorded. Qualified human mathematical examination and
formal proof verification are undocumented.

\paragraph{Tools and supporting material.}
The supporting ZIP contains the sources, checks and review evidence.
Section~2 of its Verification and Reproducibility Report describes the finite checks. See
\path{report/PLANAR_DECAGON_FINITE_STABILITY_VERIFICATION_REPORT_V1_20261120.pdf}.

\paragraph{Reuse and corrections.}
Original material is offered under CC0 1.0. Included third-party material
retains its own terms. The author's corrections form is
\url{https://tally.so/r/XxVr7O}.

\end{document}